\documentclass[runningheads,orivec]{llncs}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,booktabs,tikz}
\usepackage{cite}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newcommand{\scheme}{\textsc{SketchPSI}}

\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb Z}

\newcommand{\Adv}{\operatorname{Adv}}
\newcommand{\sid}{\mathsf{sid}}

\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{\mathsf H}
\newcommand{\lab}{\mathsf{Label}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{IACR ePrint #1}}

\spnewtheorem{claimthm}{Theorem}{\bfseries}{\itshape}
\spnewtheorem{claimlem}[claimthm]{Lemma}{\bfseries}{\itshape}
\spnewtheorem{claimcor}[claimthm]{Corollary}{\bfseries}{\itshape}
\spnewtheorem{claimprop}[claimthm]{Proposition}{\bfseries}{\itshape}
\spnewtheorem{claimdef}[claimthm]{Definition}{\bfseries}{\itshape}

\newcounter{protocol}
\begin{document}
\title{SketchPSI: Reducing Return Traffic in Private Set Intersection}
\titlerunning{SketchPSI}
\author{Zhiyi Li \and Tianpei Lu\textsuperscript{*} \and Zhan Qin \and Bingsheng Zhang \and Yuejin Du \and Kui Ren}
\authorrunning{Z. Li et al.}
\institute{Zhejiang University\\
  \textsuperscript{*}Correspondence: \email{lutianpei@zju.edu.cn}}
\maketitle

\begin{abstract}
In many private set intersection protocols, the parties first compute
pseudorandom labels that agree on common items. The sender then
transmits fingerprints so that the receiver can identify the matches.
For $2^{20}$ items per party and batch error at most $2^{-40}$, we show
that this step requires at least 60 bits per item in a single fixed-length
message if the receiver has only its labels and no additional correlated
setup state. A public-coin code comes within six bits of this bound over
the entire batch. SketchPSI uses 46.5115 bits per item across three
messages. The sender first transmits label prefixes. The receiver uses
its own labels to predict the missing suffixes, then corrects the few
prediction errors with a private query and reply. In same-host experiments
with an oblivious key-value store of rate $0.952$, SketchPSI exchanged
87.2\% fewer bytes than KKRT16 (ACM CCS~'16), 51.8\% fewer than RR22 with
Ribbon (ACM CCS~'22), and 56.0\% fewer than FastPSI (IEEE TDSC~'25),
including setup and label generation.
\end{abstract}

\section{Introduction}
In private set intersection (PSI), a receiver learns which of its
items also belong to a sender. In contact discovery, for example, a user can check which
contacts appear in a service's directory. Many PSI protocols give both parties the same
pseudorandom label for a common item~\cite{jit,kkrt,rr,volepsi}. In protocols based on vector
oblivious linear evaluation, smaller oblivious key-value stores reduce the cost of generating
these labels~\cite{rb,rr}. The receiver still has to determine which of its labels the sender
holds. We call the additional exchange needed to identify these matches the \emph{return}.

One option is to transmit a fingerprint of each label for local comparison. A single false
match can change the intersection. With $n$ items per party and independent random $b$-bit
fingerprints, a union bound over all cross-set pairs gives a false-match probability of at most
$n^2/2^b$. For $n=2^{20}$, an 80-bit fingerprint gives a bound of $2^{-40}$. Our baseline,
Tag82, uses the same label generator as SketchPSI and reserves two extra bits for other
sources of error. Tag82's sorted list of 82-bit fingerprints takes 64 bits per item after
encoding.
\newpage
At this error target, a single fixed-length message can save at most four more bits
per item if the receiver has only its labels and no additional correlated setup state.

In SketchPSI, the sender transmits only label prefixes and waits for a
private query. If a prefix matches none of the receiver's labels, the
receiver discards it. Otherwise, the receiver uses the suffix of one local
candidate as its prediction and keeps all candidates for the final
comparison. A wrong prediction requires two unrelated labels to share a
prefix. For a fixed 47-bit prefix, we expect at most $n^2/2^{47}=2^{-7}$
such pairs. Reconciliation sketches typically exploit a small set
difference~\cite{edd,minsky}. Even when the sets are disjoint, our receiver
makes few mistakes because it discards almost every prefix.

Asking for individual suffixes would tell the sender which prefixes have
local candidates. The receiver instead encrypts its selection once and
asks for linear checks on the selected suffixes. Subtracting the checks on
its predictions gives the syndrome of the prediction errors. If both
halves of a suffix are wrong, decoding the two halves independently would
locate the same error twice. Our decoder locates errors in the low half
first. At those positions the high-half decoder needs only the error
values. As Fig.~\ref{fig:overview} shows, the private query costs 13.75
bits per item and the reply just 3.7615.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1mm,y=1mm,font=\sffamily\footnotesize,
  every node/.style={inner sep=0pt},>=stealth]
\definecolor{ink}{HTML}{193349}
\definecolor{sea}{HTML}{006960}
\fill[ink!7,rounded corners=2pt] (0,0) rectangle (120,-7);
\node[anchor=west,text=ink] at (3,-3.5) {\bfseries Label generation};
\node[anchor=east,text=ink] at (117,-3.5) {VOLE \enspace$\cdot$\enspace Banded OKVS \enspace$\cdot$\enspace Label hash};
\node[text=ink] at (11,-11) {\bfseries Sender $Y$};
\node[text=ink] at (79,-11) {\bfseries Receiver $X$};
\node[anchor=east,text=ink] at (117,-11) {\bfseries Bits per item};
\draw[ink!40] (11,-14) -- (11,-36) (79,-14) -- (79,-39);
\foreach \h/\a/\b/\c/\msg/\cost/\w in {
19/11/79/ink/Prefix encoding/29/15,
27/79/11/sea/Private selection query/13.75/7.11,
35/11/79/ink/Split syndrome reply/3.7615/1.946}{
\draw[->,draw=\c,line width=.85pt] (\a,-\h) -- (\b,-\h);
\fill[\c] (\a,-\h) circle (.65);
\node[text=\c] at (45,2.7-\h) {\msg};
\fill[ink!8] (88,1-\h) rectangle (103,3-\h);
\fill[\c] (88,1-\h) rectangle (88+\w,3-\h);
\node[anchor=east,text=\c] at (117,2-\h) {\cost};
}
\fill[sea!7,rounded corners=2pt] (45,-39) rectangle (113,-49);
\node[text=sea] at (79,-42) {\bfseries Local recovery and intersection};
\node[text=sea] at (79,-46) {$X$ outputs $X\cap Y$ without feedback};
\end{tikzpicture}
\caption{SketchPSI at $n=2^{20}$. The three arrows account for
46.5115 bits per item, including one 8-bit prefix index per batch.
Label generation is charged separately.}\label{fig:overview}
\end{figure}

\paragraph{Contributions.}
For $n=2^{20}$ items per party and batch error at most $2^{-40}$, the
optimal one-message length for isolated recovery lies between $60n$ and
$60n+6$ bits. SketchPSI uses 46.5115 bits per item across three messages,
including the private query and reply. With identical label generation, we
measured 27.33\% less return traffic and 12.99\% less total traffic than
Tag82 at OKVS rate $0.952$. Section~\ref{sec:security} gives a modular
security bound for one session with one static semi-honest corruption,
assuming joint simulation of labels and transcripts.

\section{Preliminaries}\label{sec:setting}
\paragraph{One-sided PSI.}\label{sec:ideal}
The receiver $X$ and sender $Y$ each hold $n$ distinct canonical
identifiers. We also write $X,Y$ for their sets. Given public
parameters $\mathsf{pp}$ including $n$, the ideal functionality returns
\[
 \mathcal F_{\rm PSI}(X,Y)=(o_X,o_Y)=(X\cap Y,\mathsf{none}).
\]
Only $X$ learns the intersection $I=X\cap Y$. We count an abort or any
error in the reported intersection as a batch failure.

\paragraph{Simulation.}
We consider one session with at most one static semi-honest
corruption, private authenticated links and no timing leakage.
Inputs are fixed independently of the oracle tables and the parties'
independent random tapes. For corrupted role $P$ with input $x_P$
and honest peer $\bar P$, we compare the following experiments for
the full protocol $\Pi$~\cite{lindell}.
\[
\begin{aligned}
 \mathsf{Real}_P(X,Y)&=(\mathsf{View}^{\Pi}_P(X,Y),\mathsf{Out}^{\Pi}_{\bar P}(X,Y)),\\
 \mathsf{Ideal}_P(X,Y)&=(\mathcal S_P(\mathsf{pp},x_P,o_P),o_{\bar P}).
\end{aligned}
\]
Here $x_X=X$ and $x_Y=Y$. One efficient simulator per role must work
for all fixed input pairs. The view includes input, coins, state,
messages and oracle answers. Both experiments include the observer's
oracle interactions during and after execution.

\paragraph{Labels and private recovery.}
The ideal label generator $\mathcal F_{\rm lab}$ assigns independent
uniform 256-bit labels to distinct items and shares each common item's label
between the parties. It gives $X$ and $Y$ their respective indexed labels $L_X$ and $L_Y$.
Our implementation masks an oblivious key-value store (OKVS) with
correlated shares from vector oblivious linear evaluation (VOLE).
The OKVS encodes key-value pairs while hiding the keys. During the
return, the receiver privately obtains linear checks and subtracts
the corresponding checks on its predictions to obtain the error syndrome. Query privacy
relies on decisional learning with errors (LWE)~\cite{regev}, which
asks whether $(A,As+e)$ can be distinguished from a uniform pair.

\section{Communication Lower Bound}
\label{sec:lower}

Even an unbounded decoder without privacy constraints must distinguish
disjoint sets from those sharing one item and identify that item.
To formalize these two cases, let $\mathcal U$ have size $U_0\ge 2n$. In both cases we
draw a uniform $n$-subset $B$ of $\mathcal U$. In $D_j$ we then
draw an $n$-subset $A$ uniformly subject to $|A\cap B|=j$, for
$j\in\{0,1\}$. The encoder sends one fixed-length message computed
from $B$ and its coins. Given $A$ and the message, the decoder
must output $A\cap B$ without knowing $j$. All random tapes are
independent of $(A,B)$, and the decoder has no further state
correlated with $B$.

We test membership of a single element by hiding it among $n-1$ random
fillers. The test accepts only if the decoder returns that element alone.
This lets us use the batch error bound to control false positives in the
membership test.

\begin{claimthm}[One-way batch recovery]\label{thm:oneway}
Suppose the same encoder and decoder have average batch error at most
$\delta$ under each of $D_0,D_1$. Write
\[
 p_*=1-\delta-\frac{(n-1)^2}{U_0-1},\qquad
 q_*=\frac{\delta+n^2/U_0}{n}.
\]
If $0<q_*<p_*<1$, the message length $\ell$ satisfies
\begin{equation}\label{eq:kl}
 \ell\ \ge\ n\,d_2(p_*\Vert q_*)-
             \log_2\frac{U_0^n}{(U_0)_n},
\end{equation}
where $d_2$ is binary relative entropy in bits and $(U_0)_n$
denotes a falling factorial.
\end{claimthm}

\begin{proof}
Let $W$ contain the message and all tapes, so $I(B;W)\le\ell$.
Draw $Z$ uniformly from $B$. Test the joint law $(Z,W)$ against the
product law by adjoining $n-1$ distinct uniform fillers outside
$\{Z\}$ and accepting only if the decoder returns $\{Z\}$.
Under the joint law, the probability that a filler hits another member
of $B$ is at most $(n-1)^2/(U_0-1)$. Conditional on no hit, the
test runs on $D_1$ and accepts with probability at least $1-\delta$.
Under the product law, $A$ is independent of $(B,W)$ and intersects $B$
with probability at most $n^2/U_0$. On disjoint inputs the probability
of a singleton output is at most $\delta$. Given $A,W$, the test's
distinguished element is uniform in $A$. Thus the two acceptance
probabilities satisfy $p\ge p_*$ and $q\le q_*$. Data processing gives
$I(Z;W)\ge d_2(p_*\Vert q_*)$.

Independently order $B$ as $(B_i)_{i=1}^n$. Every $(B_i,W)$ has
the law of $(Z,W)$. By conditional entropy subadditivity,
$I(B;W)\ge\log_2(U_0)_n-nH(Z\mid W)$.
Substitute $H(Z)=\log_2 U_0$ to obtain~\eqref{eq:kl}.
\end{proof}

\begin{claimcor}\label{cor:60}
For $U_0=2^{256}$, $n=2^{20}$ and $\delta=2^{-40}$, one message
requires at least $62{,}914{,}560=60n$ bits.
\end{claimcor}
\begin{proof}
Here $1-p_*<2^{-39}$ and $q_*\le2^{-60}(1+2^{-176})$.
Use $d_2(p\Vert q)\ge p\log_2(1/q)-h_2(p)$, where $h_2$ is
binary entropy. We have $h_2(2^{-39})<41\cdot2^{-39}$ and
$\log_2(1+2^{-176})<2^{-175}$. The last term of~\eqref{eq:kl}
divided by $n$ is below $2^{-233}$ by summing
$-\log_2(1-x)\le4x$ for $0\le x\le1/2$. Consequently the lower
bound is within $0.000193$ bits of $60n$ from below. Since the message length is an integer,
it must be at least $60n$.
\end{proof}

\begin{claimcor}[General parameters]\label{cor:general}
For $0<q_*<p_*<1$, Theorem~\ref{thm:oneway} gives
$\ell\ge n\,d_2(p_*\|q_*)-\log_2(U_0^n/(U_0)_n)\ge
n[(1-2\delta)\log_2(n/(2\delta))-h_2(2\delta)]-n^2/(U_0\ln2)$ whenever
$U_0\ge n^2/\delta$ and $\delta<1/4$. Hence
$\ell\ge n\log_2(n/\delta)
-O(n+n\delta\log_2(n/\delta)+n\,h_2(\delta)+n^2/U_0)$.
\end{claimcor}

\begin{claimprop}[A near-matching public-coin code]\label{prop:cover}
With the parameters of Corollary~\ref{cor:60}, $60n+6$ bits suffice
in one message. The error guarantee holds for every fixed pair
of input sets of size $n$.\footnote{The lower bound need not apply when PSI
setup supplies correlated state.}
\end{claimprop}
\begin{proof}
Use public coins to sample $L=2^{60n+6}$ subsets with independent
inclusion probability $\rho=2^{-60}(1-1/(4n))$. Send the index of
the first subset covering $B$, with a default if none exists, and
intersect the indicated subset with $A$. The no-cover probability
is at most $e^{-L\rho^n}\le e^{-48}<2^{-62}$. On success, the index
depends only on inclusion bits for $B$, so each nonmember from $A$
is included with probability $\rho$. The union bound adds at most
$n\rho=2^{-40}-2^{-62}$.
\end{proof}

\section{The SketchPSI Return Protocol}
\label{sec:return}

\paragraph{A three-item example.}
The receiver holds $00|01$, $01|00$ and $11|11$, with the bar
separating prefix and suffix. The top row shows the sender's full labels.
Only the prefixes are sent at first. Positions 0 and 1 have candidates.
A dash marks a miss.
\begin{center}
\begin{tikzpicture}[x=1.65cm,y=.44cm,font=\small]
\node[anchor=east] at (-.5,0) {Sender labels (prefix $\mid$ suffix)};
\node[anchor=east] at (-.5,-1.4) {Predicted suffixes};
\node[anchor=east] at (-.5,-2.8) {Recovered suffixes};
\foreach \i/\a/\b/\c in {0/00/01/01,1/01/11/00,2/10/10/--}{
\node at (\i,0) {$\a\mid\b$};
\node at (\i,-1.4) {\c};
}
\foreach \i in {0,1}{
\draw[->] (\i,.0-.47) -- (\i,-.94);
\draw[->] (\i,-1.85) -- (\i,-2.32);
}
\node at (0,-2.8) {$01$};
\node at (1,-2.8) {$11$};
\node at (2,-2.8) {--};
\node[anchor=west] at (1.03,-2.1) {\footnotesize$\oplus\,11$};
\end{tikzpicture}
\end{center}
The selected suffixes give $01\oplus11=10$ and the predictions give
$01\oplus00=01$. Their XOR is $11$. Assuming at most one error,
the same discrepancy on odd positions locates it at position 1.
Correcting $00$ to $11$ rules out $01|00$, leaving only $00|01$.
We use field moments to handle multiple errors.

\paragraph{Prefix encoding.}
Write $\sigma$ for the 40-bit suffix and $\pi_t$ for prefix trial
$t$. Trials $0$--$3$ use disjoint 47-bit slices outside the suffix,
while trials $4$--$9$ use 47-bit hashes in independent domains on full labels.
Elias--Fano encoding ($\mathsf{EF}$)~\cite{ef} groups sorted prefixes
by their top 20 bits. Unary bucket counts cost $2n$ bits, so the
27-bit remainders and trial byte bring the total to $29n+8$ bits.

\paragraph{Split syndrome.}
Write $u=(l,h)\in K^2$ for the two suffix halves, where
$K=\F_{2^{20}}$ uses $z^{20}+z^3+1$. We use eight low moments
to locate errors. At these positions the high half needs only
the error values, allowing us to use four high moments.
Identify $0\le i<n$ with its binary expansion in $K$ and set $i^0=1$.
\begin{equation}\label{eq:syn}
 f_i(u)=\big((l i^j)_{j=0}^{7},(h i^j)_{j=0}^{3}\big)\in K^{12}.
\end{equation}
Let $u_i$ be the sender suffix at sorted position $i$.
For each matching prefix ($p_i=1$), $X$ predicts $\widehat u_i$
from its first local candidate. Adding the predicted checks to
$B^\top p$ interpreted in $K^{12}$ gives
\begin{equation}\label{eq:error}
 S=\sum_{i:p_i=1} f_i(u_i+\widehat u_i).
\end{equation}
Protocol~\ref{fig:flow} uses the private query of Section~\ref{sec:parity}
to retrieve $B^\top p$. On success the decoder returns $d_i=u_i+\widehat u_i$.
$X$ tests every candidate and sends no feedback, even on failure.

\begin{figure}[t]
\centering\small
\refstepcounter{protocol}\label{fig:flow}%
\hrule\smallskip
\textbf{Protocol \theprotocol\quad $\mathsf{Return}(L_X,L_Y)$}\hfill
$n=2^{20}$\par
\smallskip\hrule\smallskip
$\begin{array}{@{}r@{\quad}l@{}}
\textbf{Input}& L_X=(\ell_x)_{x\in X},\quad L_Y=(\ell_y)_{y\in Y}.\\[2pt]
Y & t\gets\min\{j\in\{0,\ldots,9\}:|\{\pi_j(\ell_y):y\in Y\}|=n\}
\quad(\min\varnothing:\text{ abort}).\\
 & ((a_i,u_i))_{0\le i<n}\gets\mathsf{Sort}_{\rm prefix}((\pi_t(\ell_y),\sigma(\ell_y))_{y\in Y}).\\
Y\to X & (t,w),\quad w=\mathsf{EF}((a_i)_i)\\[3pt]
X & (a_i)_i\gets\mathsf{EF}^{-1}(w),\quad A_i\gets\{x\in X:\pi_t(\ell_x)=a_i\}.\\
 & p_i\gets[A_i\ne\varnothing],\quad
 \widehat u_i\gets\sigma(\ell_{\mathsf{first}(A_i)})\ \text{if }p_i=1,\ \text{else }0.\\
 & (q,s)\gets\mathsf{Query}(p).\\
X\to Y & q\\[3pt]
Y & B_{i,*}\gets\mathsf{bits}(f_i(u_i))\in\F_2^{240},\quad R\gets\mathsf{Reply}(B,q).\\
Y\to X & R\\[3pt]
X & I_p\gets\{i:p_i=1\},\quad S\gets\mathsf{Decode}(s,p,R)+\sum_{i\in I_p} f_i(\widehat u_i).\\
 & (d_i)_{i\in I_p}\gets\mathsf{SplitRecover}(S,I_p)\quad\text{(Lemma~\ref{lem:split})}.\\
\textbf{Output} & X:\ \bigcup_{i\in I_p}\{x\in A_i:\sigma(\ell_x)=\widehat u_i+d_i\},
 \qquad Y:\ \text{no output}.
\end{array}$
\par\smallskip\hrule
\end{figure}

\paragraph{Recovery.}
Let $E_l$ contain the selected positions with incorrect low halves
and $E_h$ those with only an incorrect high half. Write $r=|E_l|$
and $h=|E_h|$. Recovering a high-half error takes one moment if its position is
known and two if the decoder must also locate it.

\begin{claimlem}[Split recovery]\label{lem:split}
Given the correct syndrome in~\eqref{eq:error}, the decoder recovers
all selected suffixes whenever $r+2h\le4$.
\end{claimlem}
\begin{proof}
The first $2t$ moments of $t$ distinct positions with nonzero
amplitudes determine all positions and amplitudes. The leading
$t$-by-$t$ Hankel matrix is $V\operatorname{diag}(d_a)V^\top$,
with $V$ Vandermonde, and is invertible. Larger trial orders are
singular. Solve for the order-$t$ recurrence, find its roots among
the selected positions, and solve for the amplitudes. A zero syndrome
gives empty support under the stated bound.

Since $r\le4$, the eight low moments suffice to locate $E_l$.
For each $a\in E_l$ we replace the high sequence by $s'_j=s_{j+1}-a s_j$. This removes
the contribution at $a$ and rescales other positions by a nonzero
factor. The remaining $4-r$ moments locate the $h$ new positions
when $2h\le4-r$. The original high moments recover the high
amplitudes on $E_l\cup E_h$ since $r+h\le4$.
\end{proof}

\paragraph{Failure probability for arbitrary intersection sizes.}
We draw an independent label for each distinct input. Among at most $2n$
draws, the probability of a full-label collision is below $2^{-215}$. We
may defer sampling a rehash value until we first need it for a given label.
In the collision-free coupling this is equivalent to assigning independent
trial outputs to all distinct inputs in advance.

\begin{claimlem}[Candidate errors]\label{lem:witness}
For the batch of $n$ items, set $\lambda=n^2/2^{47}$ and $i_j=\max\{0,5-2j\}$. Except for
the full-label coupling event, the probability that the predictions
cannot be corrected is at most
\begin{equation}\label{eq:cap}
 p_S=\sum_{j=0}^3
 \frac{\lambda^{i_j+j}2^{-20j}}{i_j!\,j!}.
\end{equation}
The probability of exhausting all trials is at most $2^{-80}$.
An incorrect match after successful correction has probability at
most $2^{-47}$.
\end{claimlem}
\begin{proof}
Each trial has sender collision probability at most
$\binom n2 2^{-47}<2^{-8}$. Disjoint slices and independent
hash domains yield the $2^{-80}$ bound for exhausting all trials.
After exposing sender labels and their trial values, the winning
trial is fixed. Each distinct wrong position has a distinct
nonmember witness. For a specified witness, a prefix hit has
probability at most $n/2^{47}$, and a high-only error also requires
a matching low half with probability $2^{-20}$. Specified distinct
nonmember witnesses are independent. When $r+2h\ge5$, choose
$j=\min(h,3)$ high-only witnesses and $i_j$ low-error witnesses.
A union bound over at most $n^{i_j+j}/(i_j!\,j!)$ choices gives
\eqref{eq:cap}. A false match after correct recovery requires both
the 47-bit prefix and the 40-bit suffix to match, giving
$n^2 2^{-87}=2^{-47}$ without conditioning on recovery success.
\end{proof}

At $n=2^{20}$ we have $\lambda=2^{-7}$ and $p_S<0.268\cdot2^{-40}$.
The factor $2^{-20j}$ arises because all $j$ high-only errors
require a match in the low half.

\section{Private Sparse Error Correction}
\label{sec:parity}

\paragraph{Query encryption.}
All 240 parities share one LWE encryption of the selection, but each
inner product needs its own decoding hint. An extra bit per hint
coordinate would cost $240\cdot1824$ reply bits, so we round both
queries and hints.
Let $q_L=2^{16}$ and $d=1824$. We first analyze a fresh uniform
public matrix $A\in\R_{q_L}^{n\times d}$ independent of the labels.
Section~\ref{sec:security} accounts for generating $A$ with public
ideal permutations.
The receiver draws $s\in\{-1,0,1\}^d$ and
$e\in\{-1,0,1\}^n$ with independent uniform entries. It computes
\[
 b=As+e+2^{15}p \pmod {2^{16}}.
\]
The shift by half the modulus turns a binary inner product into
one of two values, $0$ or $2^{15}$, before noise. To save query bits,
the receiver quantizes the first $n/4$ entries with step $g=8$
(13 bits) and the remaining entries with step $g=4$ (14 bits). Each coordinate has
its own uniform public offset $u\in\{0,\ldots,g-1\}$ and independent
fair tie bit $v$. The receiver sends the index
\[
 k=\left\lfloor (b_i+u+g/2-1+v)/g\right\rfloor
     \bmod (q_L/g).
\]
The sender lifts it to $\widetilde b_i=gk-u$ in $\R_{q_L}$.
For fixed $b_i$, the signed error $\eta_i=\widetilde b_i-b_i$
has mass $1/(2g)$ at each endpoint $\pm g/2$ and $1/g$ at
each interior integer. This distribution is independent of $b_i$
when averaging over the offset and tie bit.

\paragraph{Reply and decoding.}
Each nonzero coefficient adds noise to the column sum.
For each column $j$ of $B$, the sender complements the bits in
each region where ones form a strict majority. The resulting column
$c_j$ has at most $131{,}072$ ones in the coarse region and $393{,}216$
in the fine region. Along with two flags recording these choices,
the sender transmits
\begin{align*}
 t_j&=c_j^\top\widetilde b\pmod {q_L},&
 H_j&=A^\top c_j\pmod {q_L},
\end{align*}
where $t_j$ uses 16 bits and $H_j$ is quantized entrywise to 9 bits.
For each entry $H$ the sender uses a fresh independent uniform
offset $u'\in[0,127]$ and sends $\lfloor(H+u'+64)/128\rfloor\bmod512$.
The receiver multiplies by 128 and subtracts $u'$. The lifted error $\xi$ is uniform
on the integers $[-63,64]$. All public randomness is derived from
separate session domains.

For the lifted hint $\widetilde H_j=H_j+\xi_j$, subtracting
$\widetilde H_j^\top s$ cancels $c_j^\top As$ in the answer.
The receiver rounds $t_j-\widetilde H_j^\top s$ to the nearer of
$0$ and $2^{15}$ on the modular circle. It then XORs the selection parity
of each complemented region into the result. Rounding is correct whenever $|N_j|<2^{14}$, where
\begin{equation}\label{eq:noise}
 N_j=c_j^\top(e+\eta)-\xi_j^\top s .
\end{equation}
The 480 flags let us bound the weights in the coarse and fine regions
separately. A single flag per column would leave the weight in the coarse
region uncontrolled. All 240 columns share a secret, so we bound the noise
in each column and take a union bound over the columns.
\begin{claimlem}[Rounding]\label{lem:round}
The probability that any of the 240 parities is decoded incorrectly
is less than $2^{-49}$ in the independent randomness model.
\end{claimlem}
\begin{proof}
Fix the selection, unrounded public matrix and check columns,
leaving the secret, errors and domain-separated dithers random.
Conditioning further on the unrounded inputs shows that the dither
errors have the laws above independent of those inputs. Put
\begin{align*}
 T(x)&=(1+2\cosh x)/3,\\
 F(x)&=T(x)\cosh(x)\cosh^2(x/2),\\
 C(x)&=F(x)\cosh(2x),\\
 H(x)&=\tfrac1{128}\textstyle\sum_{a=-63}^{64}T(ax).
\end{align*}
These are respectively the ternary moment generating function,
the fine and coarse per-row factors including $e$, and the factor
for a hint error times a ternary secret. Independence within
one column and the region weight bounds give, for $x=49/10000$,
\begin{align*}
 \Pr[\exists j:\ |N_j|\ge2^{14}]
 &\le480\,e^{-2^{14}x} F(x)^{393216}\\
 &\quad{}\cdot C(x)^{131072} H(x)^{1824}<2^{-49}.
\end{align*}
The factor 480 covers both tails of all 240 columns. Bounding the
positive series for $\cosh$ and using a lower partial sum for the
exponential denominator gives a base-two log bound near $-49.4180$.
\end{proof}

Even if the receiver decodes all 240 parities correctly, the prediction
errors may exceed the capacity of the split decoder. Lemma~\ref{lem:witness}
bounds this event, while Lemma~\ref{lem:round} bounds the probability of a
decoding error in the parities.

\begin{claimthm}[Interactive return]\label{thm:return}
At $n=2^{20}$ the three return messages cost at most $48{,}770{,}824$
bits in total. On each distribution in Theorem~\ref{thm:oneway}
with $U_0=2^{256}$ the protocol recovers the batch with error probability below $2^{-40}$.
The same error target holds for any fixed intersection size when
distinct input elements receive independent random labels.
\end{claimthm}
\begin{proof}
The prefix costs $29n+8$ bits. The query costs
$13n/4+14(3n/4)=13.75n$ bits. The reply costs
\[
 64\left\lceil240(2+9d+16)/64\right\rceil
 =3{,}944{,}192\ \text{bits}.
\]
By Lemmas~\ref{lem:split}--\ref{lem:round}, a union bound over
prefix exhaustion, uncorrectable predictions, false matches, rounding
errors and full-label collisions gives error probability below $2^{-40}$. For the without-replacement laws $D_0,D_1$,
condition the independent labeling experiment on distinct labels
for distinct items. This multiplies the bound by at most
$(1-2^{-215})^{-1}$, leaving it below $2^{-40}$. Including the 13.75 query bits,
the cost is 46.5115 bits per item, compared with the one-message lower
bound of 60 bits in Corollary~\ref{cor:60}.
\end{proof}

\section{Efficient Label Generation}
\label{sec:front}

The communication bound in Theorem~\ref{thm:return} starts once both
parties have their labels. To generate them, the receiver encodes its
identifiers in a banded OKVS. The parties use VOLE to mask the table so
that their labels agree on common inputs. Our prototype obtains the VOLE
correlations from the QA-SD construction in Section~\ref{sec:qa}. The return
uses only the resulting labels and fresh randomness. For the full protocol,
we also require the label generator to satisfy the joint simulation
conditions in Section~\ref{sec:security}.

Use $F=\F_{2^{64}}$ with polynomial $x^{64}+x^4+x^3+x+1$.
This field is separate from the 20-bit locator field $K$ and
the ring of integers modulo $2^{16}$ used by the query.
Let $\Delta\in F^2$ be the sender's secret. A correlation for $m$
table cells gives $X$ a vector $U\in F^m$ and an array $C\in(F^2)^m$.
The sender holds $\Delta$ and $D\in(F^2)^m$, with
\begin{equation}\label{eq:vole}
                  D_i=C_i+U_i\Delta.
\end{equation}
Both lanes share $U_i$. In addition to~\eqref{eq:vole}, we require that
$X$'s setup view hide $\Delta$ and that $Y$'s setup view admit a hybrid in
which $U$ is uniform and independent of that view.

\paragraph{Online evaluation.}
The parties agree on the OKVS parameters and XOR two independent
128-bit contributions to obtain $\sid$. Each party hashes its items
to 256-bit digests. For each digest $z$, session-bound random-oracle
outputs specify a binary band row $L_z$ and an independent uniform
value $h_z\in F$. The receiver solves
$L_z P=h_z$ for its digests over $F$, setting free variables to
zero. If the matrix lacks full row rank, the receiver aborts. Otherwise
it sends $W=P+U$ at 64 bits per cell. The sender forms $D'=D+W\Delta=C+P\Delta$.

For a session-bound hash $\lab$ with distinct framing, the two
parties compute
\begin{align*}
 \ell_X(z)&=\lab(\sid,z,L_z C),\\
 \ell_Y(z)&=\lab(\sid,z,L_z D'+h_z\Delta).
\end{align*}
For a shared input, $L_zP=h_z$, so the two terms involving
$\Delta$ cancel and the hash arguments coincide. For $z$ outside the
receiver set, the sender's last argument equals
$L_zC+(L_zP+h_z)\Delta$. The explicit digest binding distinguishes
queries even when two intermediate values coincide.

\paragraph{Rank failure.}
We solve the table in parallel by dividing its $m$ columns into $b=4$
equal segments. Each row starts on a 64-column boundary and spans $w$
consecutive columns in one segment. Its bits are independent and fair,
including both endpoints. For each item, rejection sampling on a 64-bit
word selects one of the $M=m/64-b(w/64-1)$ legal starts uniformly and
independently. Separate parts of the accepted 512-bit block supply the
right-hand side and up to 384 coefficient bits. Any extra bits come from a
separate domain. Within each segment we eliminate rows in increasing order
of their starts and then back-substitute. No earlier pivot extends beyond
the current row's right endpoint. A minimal set of dependent rows must lie
in one segment, and its bands must form a connected interval. We can
therefore count the possible dependencies by the window that contains
their starts.

\begin{claimprop}[Segmented rank]\label{prop:rank}
For $0<s\le1$, define
\[
 a_s=\frac{ns^2}{2(1+s)M^2},\qquad
 g_s=s\left(\frac{128}{2+s}-\frac nM\right).
\]
The probability of row-rank failure is at most
\begin{equation}\label{eq:rank}
 M(1+s)^{64-w}\left(1+\sqrt{\pi/a_s}\right)
 \exp\!\left(\frac{\min(0,g_s)^2}{4a_s}\right).
\end{equation}
\end{claimprop}
\begin{proof}
A minimal binary row dependency lies in one segment and has
connected band intervals. If its starts span $D$ allowed values,
the envelope width is $w+64(D-1)$. Conditional on the starts,
each connected choice spanning this envelope has uniform XOR
over its columns. With $k$ rows in the window, the union bound gives
$\min(1,2^{k-w-64(D-1)})\le(1+s)^{k-w-64(D-1)}$.
Averaging over $k\sim\mathrm{Bin}(n,D/M)$ gives a factor
$(1+sD/M)^n$. There are at most $M$ windows for each $D$.
Using $\ln(1+z)\le z-z^2/(2(1+s))$ for $0\le z\le s$ and
$\ln(1+s)\ge2s/(2+s)$ gives the sum of $e^{-a_sD^2-g_sD}$
times $M(1+s)^{64-w}$. Replacing positive $g_s$ by zero and completing the square leaves
a Gaussian sum bounded by its peak plus its integral.
\end{proof}

We report the OKVS rate $n/m$~\cite{rb} to three decimal places.
At $n=2^{20}$, rates $0.952$ and $0.921$ correspond to
$(m,w,M)=(1{,}101{,}056,640,17{,}168)$ and
$(1{,}137{,}920,384,17{,}760)$, respectively. Substituting
$s=.097$ and $.170$, respectively, with $\pi\le22/7$ and
$\log_2 e\le1.45$, gives base-two log bounds of about $-53.04$
and $-49.25$. We use $p_R=2^{-47}$ for both rates.

\subsection{Conditional QA-SD Backend}\label{sec:qa}

To supply a mask for every table cell, our prototype expands two
weight-384 vectors using techniques from oblivious transfer (OT) extension and correlation
generation~\cite{iknp,alsz,compress,silent}. It matches each sampled
support to public buckets and uses punctured trees to share the
entries~\cite{dpf,water,half} (Appendix~\ref{app:qa}). Only this instantiation requires the following assumption.

Let $G=(\R/3\R)^{13}$, $N=|G|=1{,}594{,}323$, and $R=F[G]$.
Let $e_0,e_1\in R$ be independent. Each has a uniform size-$t$
support with $t=384$ and independent uniform nonzero entries.
For $a,u$ uniform and independent in $R$, define
$\Adv_{\mathrm{QA}}$ as the distinguishing advantage between
\begin{equation}\label{eq:qa}
       (a,e_0+a*e_1)\quad\text{and}\quad(a,u),
\end{equation}
where $*$ denotes group convolution. This is the index-two form of
decisional quasi-abelian syndrome decoding (QA-SD)~\cite[Definition~2.7]{qa}.
To limit communication and latency, we chose a 64-bit field and irregular
supports of weight 384. Table~4 of~\cite{qa} uses a 128-bit field and regular
noise. Neither that table nor the analysis of Bouillaguet et al.~\cite{qa-analysis}
gives a concrete security estimate for the distribution in~\eqref{eq:qa}.
We therefore leave $\Adv_{\rm QA}$ symbolic and make no claim about the
bit security of this parameter choice.

Let $\omega=\mathtt{0x19c9369f278adc02}$ in $F$, so that
$\omega^2+\omega=1$. Define $T_{ij}=\omega^{\langle i,j\rangle}$
using ternary digit vectors and exponents modulo three.
Orthogonality gives $T^2x=(x_{-i})_i$ since $N$ is odd, $N=1$ in $F$. Also $T(a*e)=(Ta)\odot(Te)$, where $\odot$
denotes coordinatewise multiplication. Thus $\alpha=Ta$ is uniform.
For projection $\pi_m$ onto the first $m$ coordinates, the parties
apply the same linear maps to both lanes of their shares,
preserving~\eqref{eq:vole}, and set
\begin{equation}\label{eq:spectral}
        U=\pi_m\big(Te_0+\alpha\odot Te_1\big).
\end{equation}

\begin{claimlem}[Direct use of transform coordinates]\label{lem:qa}
Any test of $(\alpha,U)$ against a uniform independent length-$m$
mask gives a test of~\eqref{eq:qa} with the same advantage before
public-tape simulation costs.
\end{claimlem}
\begin{proof}
On input $(a,s)$ send $(Ta,\pi_m Ts)$ to the test. In the real
case this is~\eqref{eq:spectral}. In the uniform case the bijection
followed by an equal-fiber projection gives the required independent
mask. Only one challenge is used.
\end{proof}

\section{Security Analysis}
\label{sec:security}

Since a party can check the return against earlier oracle answers,
simulating $\mathsf{Real}_P$ in $\mathsf{Ideal}_P$ for $\mathcal F_{\rm PSI}$
(Section~\ref{sec:setting}) requires joint simulation of labels and transcripts.
We allow $Q\le2^{64}$ external classical oracle queries in total.
We model framed hashes as programmable random oracles and public
permutations as a programmable ideal cipher with forward and inverse
access under all keys. The prototype uses SHA-256, SHA-512 and AES-128
and draws private coins from the system RNG. The proof assumes
idealized oracles and independent uniform private tapes.

Let $\Adv_{\rm DDH}$ denote the advantage for one P-256 decisional Diffie--Hellman
challenge and $\Adv_{\rm QA}$ the advantage in~\eqref{eq:qa}.
The LWE advantage $\Adv_{\rm LWE}$ compares
$(A_0,A_0s_0+e)$ with $(A_0,u_0)$
for a uniform $A_0$ with $n$ rows and 1,774 columns modulo $2^{32}$,
an independent uniform ternary secret and errors, and an independent
uniform $u_0$. The dimension and noise law follow the parameter
family in FrodoPIR~\cite[Section~5]{frodo}. Each reduction includes the cost of simulating the other components.

\subsection{Simulation of the Full Protocol}
\label{sec:rli}
\begin{claimdef}[Joint label simulation]\label{def:lab}
Let $V_P$ be the view through label generation. There must be a coupling of honest label generation with $\mathcal F_{\rm lab}$ in which the probability of abort or
mismatch in either indexed label family is at most
$\delta_{\rm LG}^{\rm corr}$. The coupling includes the agreed public state and preserves fresh return randomness.
For each role, one efficient sampler with $\mathsf{pp}$ must match
the following real distributions for every fixed input pair and
admissible observer, up to the stated distinguishing advantages.

\emph{(X)} From $X,I$ simulate $(V_X,L_X,M_Y)$ at cost $\eps_X$.
The unindexed sender multiset $M_Y$ combines the receiver labels
of $I$ with $n-|I|$ fresh independent uniform labels. No sender
indices or sender-only inputs are supplied.

\emph{(Y)} From $Y$ alone simulate $(V_Y,L_Y)$ at cost $\eps_Y$.

Both comparisons include external queries with the same oracle
state through the return and later queries, as well as the
prescribed fresh coins and public tapes. Costs exclude the common
correctness event and the privacy exception of probability at most
$\delta_{\rm LG}^{\rm priv}$; global oracle couplings are charged
separately.
\end{claimdef}

\begin{claimthm}[Modular one-session bound]\label{thm:psi}
In the model of Section~\ref{sec:setting}, let $n=2^{20}$ and
$Q\le2^{64}$. Suppose label generation satisfies
Definition~\ref{def:lab} in the coupled oracle experiment and is
followed by Protocol~\ref{fig:flow} with local decoding and no feedback.
Set $p_{\rm LG}=\delta_{\rm LG}^{\rm corr}+\delta_{\rm LG}^{\rm priv}$
and let $\eps_H$ bound separate global oracle, representation and
collision events, including the full-label collision coupling. For each $P\in\{X,Y\}$ there is an efficient
$\mathcal S_P$ such that every admissible observer distinguishes
$\mathsf{Real}_P$ from $\mathsf{Ideal}_P$ for $\mathcal F_{\rm PSI}$
with advantage at most
\begin{align}
 &\max\{\eps_X,\eps_Y+\Adv_{\rm LWE}\}+\eps_H
   +p_{\rm LG}+p_{\rm ret},\label{eq:mainbound}\\
 &p_{\rm ret}=p_S+2^{-80}+2^{-47}+2^{-49}.\nonumber
\end{align}
\end{claimthm}

\begin{proof}
Replace the honest output by $o_{\bar P}$ before changing the query,
since a uniform query need not decode correctly. Coupling both label
families costs $\delta_{\rm LG}^{\rm corr}$ and the return adds
$p_{\rm ret}$ apart from collisions in $\eps_H$. A zero coefficient
on a sender-only digest affects privacy but preserves agreement.

\emph{Corrupted receiver.}
Given $\mathsf{pp},X,I$, $\mathcal S_X$ samples $(V_X,L_X,M_Y)$ by (X) and continues with the receiver's
prescribed coins. With the same oracles, $M_Y$ determines prefix
search (including abort), sorting and, given the query, complements
and reply. Distinct prefixes fix the order independently of sender
indices. Thus (X) covers the entire continuation.

\emph{Corrupted sender.}
Since $\mathcal S_Y$ lacks $I$, first hide the selection while
the labels and setup are still real. Reduce the LWE
challenge modulo $2^{16}$, append 50 fresh uniform columns $R_0$ and
sample an independent ternary vector $s'$ of length 50. For challenge
right side $y_0$, use
\[
 A=[A_0\bmod 2^{16}\mid R_0],\qquad
 y=(y_0\bmod 2^{16})+R_0s'.
\]
Install the public matrix at its counter inputs before answering
queries in that domain, as in Appendix~\ref{app:ledger}.
Projection is an equal-fiber ring homomorphism. This gives exactly the
unshifted real distribution or the conditional uniform distribution.
Add the selection shift and quantize. For fixed offsets and tie bits,
each index has exactly $g$ preimages, so in the uniform case every
query coordinate is independent of the selection. This replaces the
receiver's query by a uniform query. The cost is $\Adv_{\rm LWE}$.

Given only $\mathsf{pp},Y$ and $\mathsf{none}$, $\mathcal S_Y$ now uses (Y), draws the uniform quantized query and computes the
response from the simulated sender state and $L_Y$. Local decoding
produces no further message. Taking the larger of the two bounds
gives~\eqref{eq:mainbound}.
\end{proof}

\subsection{Instantiation with the Fixed-Weight Generator}
\begin{claimlem}[Conditional label instantiation]\label{lem:labgen}
At $n=2^{20}$, subject to the setup comparisons in
Appendix~\ref{sec:setup} and the public and hidden oracle couplings
in Appendix~\ref{app:ledger}, the generator of Section~\ref{sec:front}
satisfies Definition~\ref{def:lab} in the stated oracle models with
\begin{align*}
 \delta_{\rm LG}^{\rm corr}&=p_R+p_H+p_B,\\
 \delta_{\rm LG}^{\rm priv}&=n/2^{64}+Q/2^{128},\\
 \eps_X&=0,\qquad \eps_Y=\Adv_{\rm DDH}+\Adv_{\rm QA}.
\end{align*}
After the oracle comparisons, the receiver simulation incurs only
statistical losses, hence $\eps_X=0$.
\end{claimlem}
\begin{proof}
Rank, placement and overflow failures give $\delta_{\rm LG}^{\rm corr}$.
Equation~\eqref{eq:vole} ensures agreement on common digests.
Distinct digests give distinct oracle inputs. Digest collisions
and oracle coupling failures enter $\eps_H$.

For (X), steps L1--L3 in Appendix~\ref{sec:setup} simulate the visible
setup without $\Delta$. Only the coupling uses hidden values. In the
independent experiment, fix the receiver's equations and $L_z$ for each
sender-only digest $z$.
Each unused $h_z$ is uniform.
By a union bound over these digests, the probability that $L_zP+h_z=0$ for
at least one of them is at most $n/2^{64}$.
\newpage
Outside this event, each indexed label query fixes at
most one two-lane $\Delta$.
With independent dummy labels the visible
experiment never uses $\Delta$, so the first-hit probability over the
entire interaction is at most $Q/2^{128}$. This gives $M_Y$ in L4.

For (Y), S1 replaces unselected OT pads and simulates corrections
jointly with later messages using the same shares (Appendix~\ref{sec:setup}).
Given the public tapes the simulated setup is independent of both
supports. S2 thus applies Lemma~\ref{lem:qa} to $P+U$ with the same
public multiplier. In S3 the sender derives $L_Y$ from its view.
The computational cost is $\Adv_{\rm DDH}+\Adv_{\rm QA}$.
For the specific label generator, the first hidden-label query is
covered by $\delta_{\rm LG}^{\rm priv}$ and is counted only once.
\end{proof}

\paragraph{Statistical loss.}
For $Q\le2^{64}$, applying Lemma~\ref{lem:labgen} and
Appendix~\ref{app:ledger} to Theorem~\ref{thm:psi} gives
\begin{equation}\label{eq:budget}
 \Adv_{\rm DDH}+\Adv_{\rm QA}+\Adv_{\rm LWE}+0.363\cdot2^{-40}.
\end{equation}
Given these oracle couplings and event counts, honest batch failure has
probability below $0.300\cdot2^{-40}$. The three advantages remain
symbolic.

\section{Performance Evaluation}\label{sec:eval}
\paragraph{Testbed.}
The receiver ran in a Linux container on an i7-12700H, and the sender
ran on a Core Ultra 7 265KF under Ubuntu. Each of the 110 rate-limited
sessions had 128 common items. We ran each configuration five times, with
four workers where supported and one channel for KKRT16. The relay added
20\,ms each way and injected no loss. The measured RTT at 100\,Mbps was
46.3\,ms. Receiver time includes protocol setup but excludes input
preparation, connection setup, disk writes and verification. Traffic
counts application bytes in both directions. The number in parentheses
after \scheme{} denotes the OKVS rate.

\begin{table}[b]
\caption{Total communication (bits per item, both directions) and median
receiver time (seconds, five runs) on the 10\,Mbps relay.}
\label{tab:mainwifi}
\centering
\small\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
& \multicolumn{2}{c}{$2^{16}$} & \multicolumn{2}{c}{$2^{18}$}
& \multicolumn{2}{c}{$2^{20}$}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}\cmidrule(lr){6-7}
Protocol & b/item & Time & b/item & Time & b/item & Time\\
\midrule
KKRT16 & 883.2 & 5.971 & 910.3 & 24.127 & 914.3 & 96.427\\
RR22 Baxos & 285.9 & 2.309 & 263.0 & 7.383 & 255.2 & 27.524\\
RR22 Ribbon & 275.3 & 2.238 & 251.1 & 7.096 & 242.9 & 26.235\\
\midrule
\scheme{} (0.952) & 228.7 & 2.677 & 140.7 & 5.143 & 117.1 & 14.726\\
\scheme{} (0.921) & 231.0 & 2.657 & 142.9 & 5.027 & 119.4 & 14.608\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Scaling with set size.}
On the 10\,Mbps relay (Table~\ref{tab:mainwifi}), SketchPSI ($0.952$) sent fewer
bits than RR22 Ribbon at every size. At $2^{16}$ items it still took 19.6\% longer.
As more items shared the fixed reply, median receiver time fell below Ribbon's by
27.5\% at $2^{18}$ and 43.9\% at $2^{20}$. At $2^{20}$, SketchPSI cut traffic by
51.77\% relative to Ribbon, 54.11\% relative to Baxos and 87.19\% relative
to KKRT16.

\begin{table}[tb]
\caption{Return ablation with the same label generator ($n=2^{20}$,
OKVS rate $0.952$). Savings are Tag82 time minus SketchPSI time within each pair.}
\label{tab:matched}
\centering\small\setlength{\tabcolsep}{5.0pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
&\multicolumn{2}{c}{Receiver time (s)} &\multicolumn{3}{c}{Paired time savings (ms)} & \\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}
Link & Tag82 & SketchPSI & Median & Min & Max & $>0$\\
\midrule
100 Mbps & 3.907 & 3.786 & $-53$ & $-233$ & $+209$ & 2/5\\
40 Mbps & 5.808 & 5.535 & $+273$ & $+99$ & $+297$ & 5/5\\
20 Mbps & 9.306 & 8.574 & $+732$ & $+507$ & $+1125$ & 5/5\\
10 Mbps & 16.446 & 14.726 & $+1753$ & $+1542$ & $+2012$ & 5/5\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Return ablation.}\label{sec:opt}
Tag82 uses the same label generator as SketchPSI. Under ideal labeling its
false-match probability is at most $2^{-42}$. At rate $0.952$, both protocols
exchanged 9,255,106 bytes before the return. Replacing Tag82's
8,388,608-byte return with SketchPSI's 6,096,353 bytes saved 27.33\% on the
return and 12.99\% overall (12.78\% at rate $0.921$). SketchPSI was faster
in all 15 pairs at 10--40\,Mbps (Table~\ref{tab:matched}). At 100\,Mbps,
SketchPSI had a lower median receiver time than Tag82 (3.786 versus
3.907\,s), yet it was faster in only two of five pairs. Taking the median of
the five within-pair differences gives Tag82 a 53\,ms advantage.

Reusing error locations cut the moment count from 16 to 12 and the return from
6,268,913 to 6,096,353 bytes (2.75\%). Median loopback time fell from 4.04 to
3.18\,s in three eight-worker trials per decoder. Independent decoding covers
$r+h\le4$. The split decoder corrected all nine tested patterns with
$r+2h\le4$ (Lemma~\ref{lem:split}) and failed on both patterns tested outside
this bound.

\begin{table}[tb]
\caption{End-to-end comparison on the same host ($n=2^{20}$). Setup included. Times are receiver medians (five verified runs per cell).}
\label{tab:xeon}
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Protocol & Traffic (MB) & 10 Mbps (s) & 100 Mbps (s)\\
\midrule
KKRT16 & 119.84 & 96.434 & 10.157\\
RR22 Baxos & 33.45 & 27.569 & 3.482\\
RR22 Ribbon & 31.83 & 26.236 & 3.354\\
FastPSI~\cite{fastpsi} & 34.86 & 28.598 & 3.956\\
\scheme{} (0.952) & 15.35 & 15.479 & 5.678\\
\scheme{} (0.921) & 15.65 & 15.602 & 5.085\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Bandwidth and latency.}
For Table~\ref{tab:xeon}, we ran two processes on a Xeon Gold 6530 (Ubuntu
22.04, four workers, 128 common items, 40\,ms relay RTT). SketchPSI ($0.952$)
exchanged 56.0\% fewer bytes than FastPSI. At 10\,Mbps its median receiver
time was 15.479\,s versus 28.598\,s for FastPSI, a 45.9\% reduction. At
100\,Mbps FastPSI finished in 3.956\,s and SketchPSI in 5.678\,s. Both
SketchPSI variants were then slower than FastPSI and RR22 but faster than
KKRT16.

\section{Related Work}
PSI constructions use public-key techniques~\cite{fn04}, OT
extension~\cite{kkrt,phasing,psz14} or oblivious pseudorandom functions
(OPRFs)~\cite{jit,internetpsi}. In OPRF-based PSI, the receiver must still determine
which of its labels the sender holds. Several protocols reduce the cost of
generating these labels~\cite{faster,volepsi}. RR22~\cite{rr} reduces label-generation costs through subfield VOLE.
Improvements to the underlying OKVS include random bands in RB-OKVS~\cite{rb}
and a bucket-based construction in FastPSI~\cite{fastpsi}. SketchPSI reduces the cost
of comparing the resulting labels. We compare protocols for equal-sized
sets and exclude those for unequal or small sets~\cite{unequal,smallpsi} as
well as circuit PSI~\cite{circuitpsi}.

Our one-way bound concerns recovery of the entire
intersection~\cite{st,hpzz,brody}. A single wrong answer counts as a batch
error, whereas approximate membership~\cite{carter} bounds the error per
query. Reconciliation sketches~\cite{sketch,minsky,edd} exploit a small
symmetric difference. Our prediction errors are sparse even on disjoint
inputs, since they require accidental prefix matches. To hide the matching
positions, the receiver uses an encrypted selection vector similar to that
in FrodoPIR~\cite{frodo}. One query returns 240 parities over the selected
rows in place of individual records.

\section{Conclusion}
For $n=2^{20}$ and batch error at most $2^{-40}$, a single fixed-length
message requires at least 60 bits per item when the receiver has only its
labels and no additional correlated setup state. SketchPSI uses 46.5115 bits
per item across three messages by predicting suffixes locally and correcting
errors privately. In paired relay trials with the same label generator and no
injected loss, SketchPSI was faster than Tag82 in all 15 pairs at 10--40\,Mbps
and in two of five at 100\,Mbps.

\appendix
\renewcommand{\theHsection}{appendix.\Alph{section}}
\section{Experimental details}\label{app:measure}
\begingroup\small
We used libPSI (\texttt{1159df1}), RR22 (\texttt{1ecfe79}) and QA384-S4.
FastPSI (\texttt{406f8ee}, YACL \texttt{620018e}) used two one-way brpc
relays. Other runs used one bidirectional relay. Timings exclude input
loading and connection setup. Wi-Fi inputs were item $i$ for
$0\le i<n$ ($X$) and $n-128\le i\le 2n-129$ ($Y$). We checked the output
against the last 128 items of $X$. Subtracting errors in both halves from
the logged high-half count gives $h$.

Version 7 batches inversions, reorganizes hint accumulation, processes rows
in stripes and radix-sorts prefixes. On Linux loopback the slower party's
median time fell by 20.0\% (four workers) and 15.1\% (eight) relative to
version 6. Byte counts were constant across versions and all five
intersection sizes. Four-worker medians including waits were 0.88\,s (setup),
0.69\,s (rows), 0.60\,s (correction), 0.81\,s (labels) and 1.57\,s
(return). In 25 two-host runs ($n=2^{20}$, rate $0.952$), median peak memory
was 692\,MiB for $X$ and 525\,MiB for $Y$. On separate hardware (loopback,
shared queue, 20\,ms each way, 1\% loss, three trials per setting), SketchPSI
($0.952$) took 1.87\,s less than Tag82 at 10\,Mbps and 0.57\,s more at
40\,Mbps.

\par\endgroup
\section{Setup and oracle comparisons}\label{sec:setup}
\label{app:games}
\paragraph{Base OT.}
On P-256 with generator $G_0$, $X$ publishes $A_1=a_1G_0$ and
$C_1=x_1G_0$. For choice $c_i$, $Y$ sends $B_i=b_iG_0+c_i C_1$.
Pad $j$ hashes the horizontal coordinate of
$a_1(B_i-jC_1)$ with session, index and branch. In L1,
translation hides $c_i$ from $X$ up to the group exceptions.
For $Y$ we use a single DDH challenge $T_1$. The unselected point
in S1 is $b_iA_1+(2c_i-1)T_1$. For random $T_1$, each horizontal
coordinate query gives at most two candidates. Until a hit,
independent strings replace the unselected pads.

\paragraph{Sender view (S1--S3).}
In S1 the simulator retains $Y$'s known parents and selected pad
in each of the 32 small trees (Appendix~\ref{sec:trees}). It samples
two fresh children at a hidden parent. The visible sibling and
selected pad determine one ciphertext, while the independent pad
makes the other uniform. The simulator uses the same siblings and
visible streams to form the payload and packed path corrections.
For a missing index $d_0$, each correction has the form
$M=w+\sum_{k\ne d_0}Z_k+Z_{d_0}$. Until a hit, each type and
octet has a fresh missing stream, so the corrections are jointly
uniform given the visible streams and any payload and path vectors
$w$. The large trees and checksums reuse these shares. On placement
failure we extend the comparison with arbitrary vectors and count
the failure probability once.

In S2 we install $\alpha$ before simulating setup. The challenge
provides $U$ in $P+U$. In the uniform branch this message hides
$P$ even given the simulated setup. In S3 the simulator samples
the message directly and computes $Y$'s labels from its state.

\paragraph{Receiver view (L2--L4).}
After L1 the simulator keeps $X$'s small trees and shares $c_g,u$.
It expands known parents in the large trees, samples the visible
sibling $u_0$ of the missing parent uniformly and computes the
selected ciphertext from the side sum. At the last split it also
samples the other ciphertext uniformly. The public cipher determines
the known leaf shares. For a uniform checksum $t_g$, the missing
share is $C_h=t_g+c_g+\sum_{j\ne h}D_j$. The simulator uses these coins, shares and
oracle tables to complete the return.

To couple this simulation to the real tables, let $v_0$ be the XOR
of the visible parents. The missing parent is $z=S_0+v_0$. At an
interior node,~\eqref{eq:twist} specifies output $u_0+Jz$ or
$u_0+(J+I)z$ at $z$. Both maps are bijective in $z$. The identity
$v=u+pS_0$ gives the real selected ciphertext. At the final level
the two keys have outputs $u_0+z$ and $z'+z$ for an independent
hidden child $z'$. The other ciphertext fixes a pad at $u+S_0$
in the opposite hash branch. The conversion entry at $z'$ has
output $C_h+b_g\Delta+z'$, uniform for fresh $z'$ conditional on
the visible data and $\Delta$.

Only the coupling reserves these entries. The visible experiment
uses ordinary lazy tables throughout the return. The coupling
accounts for any prior conflict or subsequent forward or inverse
hit. In L4 the simulator assigns independent labels to sender-only
items. Lemma~\ref{lem:labgen} accounts for the zero coefficient
and the first hidden-label query.

\section{Concrete error accounting}\label{app:ledger}
For~\eqref{eq:mainbound} we count public table conflicts and hits on
reserved entries, including the first hidden-label query of
Lemma~\ref{lem:labgen}.
Write $\beta(B)=\binom B2/2^{128}$ and $J_q=Q+2^{36}$, including
internal calls. With distinct counter domains, the matrix uses
$B_L=nd/8$ blocks and the public bucket maps and multiplier use
$B_A=32\lceil N/128\rceil+8\lceil N/16\rceil$ blocks. Install
distinct challenge blocks in the target permutation and extend by
a uniform bijection on the unused range. The corresponding
switching losses are $2\beta(B_L)$ and $4\beta(B_A)$. The
$K_0=16\cdot1024+6$ key offsets are distinct. Before sampling
the session string, each occupied key rules out at most $K_0$
strings. We allow eight such key comparisons.

We bound first hits in the visible experiment, which ignores the
entries reserved in the coupling. In S1, the OT index and branch
identify the unselected pad. The tree and level locate the hidden
parent in a small tree. For a stream query, its type, octet, leaf and block
identify the call that uses the missing seed.

In L2, the tree and level likewise locate the interior parent.
At the final split in L3, the left and right keys select separate
entries for the last parent of a given tree. The tree, level and branch identify the
other hash pad, while the tree and conversion key identify the
missing leaf. Thus a query can hit at most one hidden entry in
each of the eight families. Taking a union bound over $J_q$ calls,
two directions, two roles and four passes per role gives
$8\cdot2\cdot2\cdot4 J_q/2^{128}=128J_q/2^{128}$.

For group order $\ell_G$, adding the DDH point hit, digest and label
collisions, group exceptions and row rejection ($2^{-120}$) gives
\begin{align*}
\delta_{\rm sim}={}&(128+8K_0)J_q/2^{128}+4J_q^2/2^{256}+Q/2^{128}\\
 &+(2Q+12\cdot256)/(\ell_G-1)+2^{-120}+2\beta(B_L)+4\beta(B_A).
\end{align*}
Thus $\delta_{\rm sim}=\eps_H+Q/2^{128}$. At $Q=2^{64}$,
$\log_2\delta_{\rm sim}\simeq-46.998$. Including
$p_R+p_H+p_B+p_{\rm ret}$ brings the total to $0.29272\cdot2^{-40}$.
The additional $n/2^{64}$ term for privacy raises it to
$0.35522\cdot2^{-40}$. Both calculations assume the event counts
and internal-call bound above.

\section{Placement and tree expansion}\label{app:qa}\label{sec:placement}
Each coordinate has four independent bucket choices, one uniform
choice in each group of 128 buckets. A bucket holds $2^{14}$ leaves
indexed by the ranks of its coordinates in increasing order.
For each support, an augmenting-path algorithm assigns its points
to distinct buckets. Each unused bucket gets a random hole with
zero payload.
\begin{claimlem}[Placement]\label{lem:placement}
Under independent public tape bits, $p_H<2^{-71}$ bounds matching
failure of either support and $p_B<2^{-200}$ bounds bucket overflow.
\end{claimlem}
\begin{proof}
A Hall witness of size $k$ needs $k-1$ buckets across all four
groups, so $k\ge5$. For fixed distinct support points and a
fixed bucket set, the probability per point is at most
$((k-1)/512)^4$ by the arithmetic-geometric mean inequality.
Thus $p_H\le 2\sum_{k=5}^{384}\binom{384}{k}\binom{512}{k-1}
((k-1)/512)^{4k}$. For each bucket take the moment at $5/4$ of its
$\mathrm{Bin}(N,1/128)$ load to obtain
$p_B\le512(513/512)^N(4/5)^{16384}$.
\end{proof}

\paragraph{Expansion.}\label{sec:trees}
The 256 base OT choices encode $\Delta$ and $S_0$ in 32 octets. Two padded XORs per level of each depth-eight
tree let $Y$ recover all leaves except $d_0$, the selected octet.
Let $\iota(k)$ insert $k$ at the octet's position in the two
lanes. For a payload vector $b$, $X$ sends $M=b+\sum_k Z_k$.
It keeps $\sum_k\iota(k)Z_k$, and $Y$ keeps
$\sum_{k\ne d_0}\iota(k\oplus d_0)Z_k+\iota(d_0)M$. Summing
over the payload octets gives $c_g+d_g=b_g\Delta$. The path
octets use the binary version, giving $v=u+pS_0$.

In each depth-14 tree with root $S_0$, the interior split is
\begin{equation}\label{eq:twist}
 J(a,b)=(b,a+b),\qquad L=E_k(z)+Jz,\qquad R=L+z.
\end{equation}
Each level sums to $S_0$. From $R_\Sigma+v$ and $u$, $X$ recovers its
path-side sum and subtracts known terms to get the sibling.
The final children $E_{k_i}(z)+z$ use distinct keys. The ciphertexts
$R_\Sigma+\HH_0(v)$ and $L_\Sigma+\HH_1(v+S_0)$ use tree and level
domains. Each leaf yields $D_j=E_{k'}(z')+z'$ under a new key.
Using the sender's $d_g+\sum_jD_j$, $X$'s own $c_g$ and the known leaves,
$X$ recovers $C_h=D_h+b_g\Delta$. XORing each coordinate's four candidates
gives difference $e_i[j]\Delta$. Apply~\eqref{eq:spectral} in
both lanes to obtain~\eqref{eq:vole}.

\end{document}